\documentclass[11pt,a4paper,onecolumn]{article}

\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{array}
\usepackage{placeins}

\definecolor{citeblue}{HTML}{1B4F72}
\definecolor{linkburgundy}{HTML}{7B241C}
\definecolor{urlteal}{HTML}{116466}

\usepackage[
  colorlinks=true,
  citecolor=citeblue,
  linkcolor=linkburgundy,
  urlcolor=urlteal
]{hyperref}

\newtheoremstyle{result}{10pt}{8pt}{\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\numberwithin{equation}{section}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\diag}{diag}

\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}

\title{\textbf{A Sharp Noise Window for Polar Filtering}}
\author{Samuil Petkov\\[4pt]
\small \'{E}cole Normale Sup\'{e}rieure -- PSL, Paris, France}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A linear map must send several overlapping inputs to orthogonal targets.
Least squares can amplify noise along nearly redundant directions.
We ask when an inverse square root of the input Gram matrix
gives smaller mean squared prediction error than either full inversion
or simple summation. After optimizing one scalar for each rule, we prove
that this happens on an interval of noise levels whose upper endpoint is
at least nine times its lower endpoint. The factor is sharp. We characterize
all spectra that attain it and derive the same interval for noise in the
map and for noise in the test inputs.
\end{abstract}


\section{How much of the overlap should one remove?}

Suppose that two unit inputs are almost parallel, but their prescribed
outputs are orthogonal unit vectors. A map that fits both pairs exactly
has to send a small difference to a vector of length $\sqrt{2}$. The map
will amplify any error in the input along that difference. At the opposite
extreme, if we simply add the two rank-one maps, each input will produce
almost the sum of the two targets.

The polar factor of the input matrix provides a third choice. It replaces
each positive singular value by one while keeping the singular directions
fixed~\cite{higham1986}. In the prediction problem this amounts to applying
an inverse square root where least squares would apply an inverse.
The comparison depends on scale. We allow each of the three rules to
choose its own best overall multiplier at each noise level.

A closely related comparison arose in multiuser detection. Different
senders transmit along overlapping directions. The matched filter
correlates the received signal with these directions, the decorrelator
inverts their Gram matrix, and the orthogonal receiver uses the nearest orthonormal directions. Eldar and Oppenheim~\cite{eldar2002} compared
these detectors numerically. Eldar and Chan~\cite{eldar2003whitening}
identified the polar factor in the orthogonal receiver and reported
lower bit-error probabilities than both alternatives over a range of
signal-to-noise ratios.
Eldar and Shamai~\cite{eldar2005covariance} studied the limiting performance
of a larger family of receivers. We ask how narrow the range of advantage can be for a \emph{fixed finite design}, when the loss is the
average squared error across the targets.

\section{The comparison}

Let $v_1,\ldots,v_T$ be linearly independent inputs in $\R^d$ and
$u_1,\ldots,u_T$ orthonormal targets in $\R^b$. Write $V$ and $U$
for the matrices with these columns. The overlaps form the Gram matrix
$G=V^\top V$. We normalize $\tr G=T$ and assume $G\ne I_T$.
Thus its eigenvalues $\lambda_1,\ldots,\lambda_T$ are positive, have
mean one and are not all equal.

We take as given a thin singular value decomposition $V=P\Lambda^{1/2}Q^\top$,
where $\Lambda=\diag(\lambda_i)$, $P^\top P=I_T$ and $Q$ is orthogonal. The sum of the individual maps is
$W=\sum_i u_iv_i^\top=UV^\top$. A spectral filter multiplies $W$
on the right by
\[
  F_g=P\diag\bigl(g(\lambda_i)\bigr)P^\top.
\]
We choose $g$ before seeing the noise. On clean inputs,
$WF_gV=UQ\diag(\lambda_i g(\lambda_i))Q^\top$.
The three choices we compare are
\[
  \underbrace{\alpha}_{\text{summation}},\qquad
  \underbrace{\alpha/\sqrt\lambda}_{\text{polar}},\qquad
  \underbrace{\alpha/\lambda}_{\text{least squares}}.
\]
On the input span a constant filter acts as scalar multiplication.
At $\alpha=1$ the last rule fits the targets exactly. The middle rule
gives $WF_g=UQP^\top$, which uses the transpose of the polar factor
$PQ^\top$ of $V$.

\paragraph{Two ways to add noise.}
Let $\nu>0$. We measure the expected squared Frobenius norm of the
prediction error, divided by $T$. In the first experiment we observe
a noisy map. In the second the map is exact and the inputs presented
at prediction time are noisy. The targets stay fixed in both.
\begin{align}
 R_W(g)&=T^{-1}\E\|(W+E)F_g V-U\|_F^2,
 &\E E&=0,\quad \E[E^\top E]=\nu I_d,\label{e:w}\\
 R_V(g)&=T^{-1}\E\|WF_g(V+Z)-U\|_F^2,
 &\E Z&=0,\quad \E[z_jz_j^\top]=\tfrac{\nu}{T}I_d.\label{e:v}
\end{align}
Here $z_j$ is column $j$ of $Z$ and the last condition holds for every
$j$. All stated moments are integrable. The columns may be dependent.
The factor $1/T$ gives $\E[ZZ^\top]=\nu I_d$, which puts the experiments
on the same scale.

For either risk, let $R_S^*,R_P^*,R_L^*$ denote the respective minima
over $\alpha\in\R$ for summation, polar filtering and least squares.
Write $m_s=T^{-1}\sum_i\lambda_i^s$ and $q=m_{1/2}^2$.

\begin{theorem}\label{t:main}
In both experiments, polar filtering has strictly smaller optimized risk
than both alternatives precisely when
\begin{equation}\label{e:window}
   \nu_-<\nu<\nu_+,\qquad
   \nu_-=\frac{1-q}{q\,m_{-1}-1},\qquad
   \nu_+=\frac{q\,m_2-1}{1-q}.
\end{equation}
Both endpoints are positive and $\nu_+/\nu_-\ge 9$.

Equality holds precisely when the spectrum consists of two levels $a$
and $1/a$, with $a>1$, and the multiplicity of $1/a$ is $a$ times that
of $a$. Every dimension $T\ge3$ admits such a design with unit inputs.
\end{theorem}

Thus even in the narrowest case the interval spans a factor of three
in noise amplitude. The statement concerns the sign of a risk difference.
It places no lower bound on the size of the improvement.

\section{Deriving the two endpoints}

\paragraph{One risk for both experiments.}
Use $\|A\|_F^2=\tr(A^\top A)$ and expand the square.
The cross term vanishes by centering. The common deterministic
error $WF_gV-U$ has squared norm $\sum_i(\lambda_i g(\lambda_i)-1)^2$
since $U^\top U=I_T$. In~\eqref{e:w}, writing $C=F_gV$ gives
$\E\|EC\|_F^2=\nu\|C\|_F^2$. In~\eqref{e:v}, writing $D=WF_g$ gives
$\E\|DZ\|_F^2=\nu\|D\|_F^2$.
Both $C=P\diag(\sqrt{\lambda_i}g(\lambda_i))Q^\top$ and
$D=UQ\diag(\sqrt{\lambda_i}g(\lambda_i))P^\top$
have squared norm $\sum_i\lambda_i g(\lambda_i)^2$. Hence
\begin{equation}\label{e:risk}
 R(g)=\frac{1}{T}\sum_{i=1}^{T}
 \left[(\lambda_i g(\lambda_i)-1)^2+\nu\lambda_i g(\lambda_i)^2\right].
\end{equation}
This expression explains the different responses to a small eigenvalue.
At unit scale the noise terms for least squares, polar filtering and
summation are respectively $\nu/\lambda$, $\nu$ and $\nu\lambda$.

\paragraph{Optimizing the multiplier.}
Substitution in~\eqref{e:risk} gives three quadratics. Completing the
square gives their minima in the right column below.
\begin{equation}\label{e:risks}
\begin{aligned}
 R_S(\alpha)&=1-2\alpha+(m_2+\nu)\alpha^2,
 & R_S^*&=1-\frac{1}{m_2+\nu},\\
 R_P(\alpha)&=1-2m_{1/2}\alpha+(1+\nu)\alpha^2,
 & R_P^*&=1-\frac{q}{1+\nu},\\
 R_L(\alpha)&=1-2\alpha+(1+\nu m_{-1})\alpha^2,
 & R_L^*&=1-\frac{1}{1+\nu m_{-1}}.
\end{aligned}
\end{equation}
The corresponding multipliers are $1/(m_2+\nu)$,
$m_{1/2}/(1+\nu)$ and $1/(1+\nu m_{-1})$.

\paragraph{The sign of the differences.}
To see which denominators are positive, put $x_i=\sqrt{\lambda_i}$
and $c=1/m_{1/2}$. The $x_i$ have mean square one and are not all
equal, so $c>1$. Give index $i$ weight $w_i=cx_i/T$. We use
$\langle\,\cdot\,\rangle$ for an average with these weights. The useful
feature of this choice is that $x$ and its reciprocal have the same mean,
\[
 \langle x\rangle=\langle x^{-1}\rangle=c,\qquad
 \langle x^3\rangle=c\,m_2,\qquad \langle x^{-3}\rangle=c\,m_{-1}.
\]
Strict convexity of the cube on the positive half-line gives
\begin{equation}\label{e:excess}
 A=\langle x^3\rangle-c^3=c^3(qm_2-1)>0,\qquad
 B=\langle x^{-3}\rangle-c^3=c^3(qm_{-1}-1)>0.
\end{equation}
Since $q=1/c^2<1$, both endpoints in~\eqref{e:window} are positive.
The two comparisons in~\eqref{e:risks} now reduce to
\[
 R_P^*<R_L^*\ \Longleftrightarrow\ \nu(qm_{-1}-1)>1-q,\qquad
 R_P^*<R_S^*\ \Longleftrightarrow\ \nu(1-q)<qm_2-1.
\]
We have yet to show that any noise level satisfies both inequalities.

\section{Where the factor of nine comes from}

By~\eqref{e:window} and~\eqref{e:excess}, the desired inequality is
\begin{equation}\label{e:AB}
    AB\ \ge\ 9c^2(c^2-1)^2.
\end{equation}
Separate applications of convexity only told us that each factor
was positive. To retain information about their product, we put both
variables into a single cubic. For $r>0$ define
\[
  z=rx+(rx)^{-1},\qquad \bar z=\langle z\rangle=(r+r^{-1})c.
\]
Then $z^3-3z=r^3x^3+r^{-3}x^{-3}$. The tangent remainder for
$f(z)=z^3-3z$ is
\[
  f(z)-f(\bar z)-f'(\bar z)(z-\bar z)
       =(z-\bar z)^2(z+2\bar z).
\]
Its average is nonnegative, and can vanish only if all the $z_i$ agree.
Subtracting $(r^3+r^{-3})c^3$ from $\langle f(z)\rangle\ge f(\bar z)$ gives
\begin{equation}\label{e:tangent}
 r^3A+r^{-3}B
 \ \ge\ 3(r+r^{-1})c(c^2-1)
 \ \ge\ 6c(c^2-1).
\end{equation}
Choose $r=(B/A)^{1/6}$. The left side becomes $2\sqrt{AB}$,
which proves~\eqref{e:AB}.

\paragraph{Equality.}
The second inequality in~\eqref{e:tangent} forces $r=1$, and the
first then forces $x_i+1/x_i=2c$ for each $i$. The roots are
$u=c+\sqrt{c^2-1}$ and $1/u$. Both must occur. Since
$\langle x\rangle=\langle 1/x\rangle$, the two roots have equal
total weight. In the original spectrum this gives $a=u^2$ and
exactly $a$ times as many copies of $1/a$ as of $a$.
Conversely, those multiplicities give equal total weight to the two
roots. Hence $A=B$ and $z$ is constant at $r=1$. Both steps
in~\eqref{e:tangent} are equalities.

\paragraph{A design attaining the bound.}
For each $T\ge3$ take unit inputs whose pairwise inner products are all
$\gamma=(T-2)/(T-1)$. Indeed, if $\mathbf{1}$ denotes the column of ones,
the matrix
\[
  G=(1-\gamma)I_T+\gamma\mathbf{1}\mathbf{1}^\top
\]
has eigenvalue $T-1$ on $\mathbf{1}$ and $1/(T-1)$ on its orthogonal
complement. Both are positive, so this is a Gram matrix. For example,
choose an orthogonal matrix $Q$ with first column $-\mathbf{1}/\sqrt T$
and take $V=\Lambda^{1/2}Q^\top$, listing the larger eigenvalue first.
This completes the proof of Theorem~\ref{t:main}.\hfill$\square$

For this family $q=4(T-1)/T^2$ and $m_2=m_{-1}=(T^2-3T+3)/(T-1)$.
The window is always $(1/3,3)$. At its geometric midpoint $\nu=1$
the two alternatives tie and the polar risk is $1-2(T-1)/T^2$.

\section{What changes if the gains are free?}

All three rules tie their gains across directions through a single scalar.
If we remove this restriction, completing the square in each summand of
\eqref{e:risk} gives
\[
 R(g)=\frac{1}{T}\sum_i\left[
 \frac{\nu}{\lambda_i+\nu}+
 \lambda_i(\lambda_i+\nu)
 \left(g(\lambda_i)-\frac{1}{\lambda_i+\nu}\right)^2\right].
\]
The minimizer is the ridge filter~\cite{hoerl1970} with penalty $\nu$,
so $g(\lambda)=1/(\lambda+\nu)$.
For the sharp example above, a single polar multiplier can match it
exactly at $\nu=1$. Indeed the multiplier would have to be
$\sqrt{\lambda}/(\lambda+\nu)$ at both reciprocal levels, and these
two numbers coincide precisely at that noise level.

\paragraph{Interpretation for model merging.}
Uniformly averaging model parameters~\cite{wortsman2022} and adding changes to a
common base model~\cite{ilharco2023} both use a single scale for a sum.
Other methods use curvature to weight parameters~\cite{matena2022},
fit the responses of a layer~\cite{jin2023}, orthogonalize task singular
vectors~\cite{gargiulo2025tsv}, or combine common and task-specific
subspaces~\cite{marczak2025isoc}.
The prediction problem here isolates the effect of overlapping inputs
when each update has rank one. The filter uses the known singular
directions of $V$ even when we observe a noisy sum. Estimating those
directions from the noisy sum would change the experiment. So would
measuring the classification accuracy of an entire network.

\section{An inequality for two probability distributions}

The same argument compares the two directions of the chi-squared
divergence. Let $p$ and $s$ be distinct positive probability vectors on
the same finite set. Put
\[
  X=\sum_i\frac{(p_i-s_i)^2}{s_i},\quad
  Y=\sum_i\frac{(s_i-p_i)^2}{p_i},\quad
  b_0=\sum_i\sqrt{p_i s_i},\quad D=b_0^{-2}-1 .
\]
Here $b_0$ measures overlap. The strict Cauchy--Schwarz inequality gives $0<b_0<1$.

\begin{corollary}\label{c:chi}
The excesses $X-D$ and $Y-D$ are positive and satisfy
\[
    (X-D)(Y-D)\ge9D^2.
\]
Equality holds precisely when
$\sqrt{p_i/s_i}+\sqrt{s_i/p_i}=2/b_0$ for every $i$.
Consequently $X+Y\ge8D$ and $XY\ge16D^2$.
\end{corollary}

\begin{proof}
Set $x_i=\sqrt{p_i/s_i}$ and $w_i=\sqrt{p_i s_i}/b_0$. With
$c=1/b_0$, the weighted means of $x$ and $1/x$ again equal $c$.
Moreover $\langle x^3\rangle=c(1+X)$ and
$\langle x^{-3}\rangle=c(1+Y)$. Thus $A=c(X-D)$,
$B=c(Y-D)$ and $c^2-1=D$. Apply~\eqref{e:AB} and the equality
argument following it.
The arithmetic mean of the excesses is at least their geometric mean,
which is at least $3D$. This proves the sum bound. Expanding the
shifted product now gives $XY\ge D(X+Y)+8D^2\ge16D^2$.
\end{proof}

Simi\'c, Alzaid and Aydi~\cite[Theorem~3.1]{simic2020} bound the sum
and product below by $8H^2$ and $16H^4$, respectively, where
$H^2=\sum_i(\sqrt{p_i}-\sqrt{s_i})^2=2(1-b_0)$ is the squared Hellinger
distance in their convention. The bounds above are strictly larger for
distinct vectors, since
\[
  D-H^2=\frac{(1-b_0)^2(1+2b_0)}{b_0^2}>0 .
\]

\section*{Computational assistance}
AI assistants contributed to the analysis, drafting and Lean proofs.
The \href{https://github.com/SamPetkov/polar-noise-window}{Lean proofs and verification logs} cover the finite comparison, its sharpness and the divergence inequality.

\begingroup
\small
\let\oldthebibliography\thebibliography
\renewcommand{\thebibliography}[1]{\oldthebibliography{#1}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\bibliographystyle{unsrt}
\bibliography{references}

\begin{thebibliography}{10}

\bibitem{higham1986}
Nicholas~J. Higham.
\newblock Computing the polar decomposition---with applications.
\newblock {\em SIAM Journal on Scientific and Statistical Computing},
  7(4):1160--1174, 1986.
\newblock \href{https://doi.org/10.1137/0907079}{doi:10.1137/0907079}.

\bibitem{eldar2002}
Yonina~C. Eldar and Alan~V. Oppenheim.
\newblock Orthogonal multiuser detection.
\newblock {\em Signal Processing}, 82(2):321--325, 2002.
\newblock
  \href{https://doi.org/10.1016/S0165-1684(01)00192-X}{doi:10.1016/S0165-1684(01)00192-X}.

\bibitem{eldar2003whitening}
Yonina~C. Eldar and Albert~M. Chan.
\newblock An optimal whitening approach to linear multiuser detection.
\newblock {\em IEEE Transactions on Information Theory}, 49(9):2156--2171,
  2003.
\newblock
  \href{https://doi.org/10.1109/TIT.2003.815761}{doi:10.1109/TIT.2003.815761}.

\bibitem{eldar2005covariance}
Yonina~C. Eldar and Shlomo Shamai~(Shitz).
\newblock A covariance shaping framework for linear multiuser detection.
\newblock {\em IEEE Transactions on Information Theory}, 51(7):2426--2446,
  2005.
\newblock
  \href{https://doi.org/10.1109/TIT.2005.850049}{doi:10.1109/TIT.2005.850049}.

\bibitem{hoerl1970}
Arthur~E. Hoerl and Robert~W. Kennard.
\newblock Ridge regression: biased estimation for nonorthogonal problems.
\newblock {\em Technometrics}, 12(1):55--67, 1970.
\newblock
  \href{https://doi.org/10.1080/00401706.1970.10488634}{doi:10.1080/00401706.1970.10488634}.

\bibitem{wortsman2022}
Mitchell Wortsman, Gabriel Ilharco, Samir~Yitzhak Gadre, Rebecca Roelofs,
  Raphael Gontijo-Lopes, Ari~S. Morcos, Hongseok Namkoong, Ali Farhadi, Yair
  Carmon, Simon Kornblith, and Ludwig Schmidt.
\newblock Model soups: averaging weights of multiple fine-tuned models improves
  accuracy without increasing inference time.
\newblock In {\em Proceedings of the 39th International Conference on Machine
  Learning (ICML)}, volume 162 of {\em Proceedings of Machine Learning
  Research}, pages 23965--23998, 2022.
\newblock \href{https://proceedings.mlr.press/v162/wortsman22a.html}{PMLR}.

\bibitem{ilharco2023}
Gabriel Ilharco, Marco~Tulio Ribeiro, Mitchell Wortsman, Suchin Gururangan,
  Ludwig Schmidt, Hannaneh Hajishirzi, and Ali Farhadi.
\newblock Editing models with task arithmetic.
\newblock In {\em The Eleventh International Conference on Learning
  Representations (ICLR)}, 2023.
\newblock \href{https://openreview.net/forum?id=6t0Kwf8-jrj}{OpenReview}.

\bibitem{matena2022}
Michael~S. Matena and Colin~A. Raffel.
\newblock Merging models with {F}isher-weighted averaging.
\newblock In {\em Advances in Neural Information Processing Systems (NeurIPS)},
  volume~35, pages 17703--17716, 2022.
\newblock
  \href{https://doi.org/10.52202/068431-1287}{doi:10.52202/068431-1287}.

\bibitem{jin2023}
Xisen Jin, Xiang Ren, Daniel Preo{\textcommabelow t}iuc-Pietro, and Pengxiang
  Cheng.
\newblock Dataless knowledge fusion by merging weights of language models.
\newblock In {\em The Eleventh International Conference on Learning
  Representations (ICLR)}, 2023.
\newblock \href{https://openreview.net/forum?id=FCnohuR6AnM}{OpenReview}.

\bibitem{gargiulo2025tsv}
Antonio~Andrea Gargiulo, Donato Crisostomi, Maria~Sofia Bucarelli, Simone
  Scardapane, Fabrizio Silvestri, and Emanuele Rodol{\`a}.
\newblock Task singular vectors: reducing task interference in model merging.
\newblock In {\em Proceedings of the IEEE/CVF Conference on Computer Vision and
  Pattern Recognition (CVPR)}, pages 18695--18705, 2025.
\newblock
  \href{https://doi.org/10.1109/CVPR52734.2025.01742}{doi:10.1109/CVPR52734.2025.01742}.

\bibitem{marczak2025isoc}
Daniel Marczak, Simone Magistri, Sebastian Cygert, Bart{\l}omiej Twardowski,
  Andrew~D. Bagdanov, and Joost van~de Weijer.
\newblock No task left behind: isotropic model merging with common and
  task-specific subspaces.
\newblock In {\em Proceedings of the 42nd International Conference on Machine
  Learning (ICML)}, volume 267 of {\em Proceedings of Machine Learning
  Research}, pages 43177--43199, 2025.
\newblock \href{https://arxiv.org/abs/2502.04959v3}{arXiv:2502.04959v3}.

\bibitem{simic2020}
Slavko Simi\'c, Sara~Salem Alzaid, and Hassen Aydi.
\newblock On the symmetrized {$s$}-divergence.
\newblock {\em Open Mathematics}, 18(1):378--385, 2020.
\newblock
  \href{https://doi.org/10.1515/math-2020-0027}{doi:10.1515/math-2020-0027}.

\end{thebibliography}
\endgroup

\end{document}